\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\usepackage{accsupp}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\SO}{SO}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\Lq}{\Lambda_q}

\title{The Mathieu property for quadratic complements}
\author{Roy van Rijn}
\date{}
\hypersetup{pdftitle={The Mathieu property for quadratic complements},pdfauthor={Roy van Rijn}}

\begin{document}
\maketitle

\begin{abstract}
For a nondegenerate quadratic form \(q\) of dimension \(N\ge1\) over a
characteristic-zero field, the kernel of the normalized rotation and
scaling trace on \(\{q\ne0\}\) is Mathieu--Zhao exactly when \(N\le2\).
In every higher dimension a single witness attains the minimum pole
order, numerator degree and polynomial multiplier degree, namely
\(1,3,1\). A second witness gives sharp degree cutoffs for its detecting
multipliers. For an arbitrary regular phase, testing finitely many
multipliers at one computable order decides eventual vanishing
against every fixed multiplier. For phases affine in the angular
variable, a Laurent support criterion suffices. Over \(\mathbb R\),
the kernel of the special orthogonal Reynolds projection is
Mathieu--Zhao exactly when \(q\) is definite or \(N\le2\).
\end{abstract}

\section{A simple-pole counterexample in dimension three}

Take \(q=x^2+y^2+z^2\) over \(\mathbb Q\) and let \(\Lq\) be the normalized
trace on \(\mathbb Q[x,y,z,q^{-1}]\) invariant under rotations and scalar
multiplication. The function
\[
   p=\frac{(1+x)(1+2x-y^2-z^2)}{q}
\]
satisfies, for every \(m\ge1\),
\begin{equation}\label{eq:opening}
   \Lq(p^m)=0,\qquad \Lq(xp^m)=\frac{2^m}{m+1}\ne0 .
\end{equation}
The witness has a single pole along \(q=0\), and the same linear
multiplier \(x\) works at every order. Proposition~\ref{prop:linear}
gives the calculation over any characteristic-zero field.

For a nondegenerate form \(q\) on a \(K\)-vector space \(V\), write
\[
 X_q=\{q\ne0\},\qquad \mathcal O(X_q)=K[V,q^{-1}],
 \qquad G_q=\SO(q)\times\Gm .
\]
The two factors act by isometries and scalar multiplication.
The trace \(\Lq\) is the unique \(G_q\)-invariant linear functional
taking \(1\) to \(1\). Call \(F\) \emph{pure} if \(\Lq(F^m)=0\) for
every \(m\ge1\). The kernel is a Mathieu--Zhao subspace if, for every
pure \(F\) and every fixed multiplier \(h\in\mathcal O(X_q)\), the
marked moments \(\Lq(hF^m)\) vanish for all sufficiently large \(m\).

\begin{theorem}\label{thm:main}
Let \(K\) have characteristic zero and \(q\) be nondegenerate of
dimension \(N\ge1\). Then
\[
   \boxed{\ker\Lq\text{ is a Mathieu--Zhao subspace}
          \quad\Longleftrightarrow\quad N\le2.}
\]
For \(N\ge3\) there is an explicit pure \(F\in\mathcal O(X_q)\) for
which \(\Lq(q^{N-2}F^m)\ne0\) for every \(m\ge1\). The function \(F\)
is not a unit times a proper power over an algebraic closure.
\end{theorem}

In dimensions one and two the split trace is a Laurent constant term.
For \(N\ge3\), take an orthogonal splitting \(q=A+B\) of ranks \(2\)
and \(M=N-2\). The ratio \(B/q\) has moments \(M/(M+2j)\).
Scalar invariance then reduces the mixed trace to a Laurent
coefficient of a polynomial integral. At the endpoint of that
integral, the pure moment selects a coefficient above the degree
of a polynomial, and multiplication by \(q^M\) selects the leading
coefficient. The same calculation identifies the least polynomial
degree needed to detect a failure for this \(F\).

Sections~\ref{sec:positive}--\ref{sec:cutoff} prove the dimension
cutoff over \(K\) by direct trace calculations and give explicit
detecting multipliers. The complex cutoff and the existence of
fixed detecting multipliers also follow from Long's spherical
classification \cite[Thm.~1.1]{Long}. For that comparison, write
\(q=2xy+q_0(z)\) for \(N\ge3\), with \(b_0\) the symmetric bilinear
form of \(q_0\). The isometries
\[
 (x,y,z)\longmapsto
 \bigl(x,\,y-b_0(z,u)-xq_0(u)/2,\,z+xu\bigr)
 \qquad(u\in\mathbb C^{N-2})
\]
form a unipotent group normalized by the torus scaling \(x,y\)
inversely. Together with the scalar torus they form a connected
solvable subgroup of \(G_q\). On \(x\ne0\) they can set \(z=0\),
\(q=1\), and \(x=1\), so a Borel subgroup has an open orbit in \(X_q\).
The stabilizer of a norm-one vector is reductive. The scalar factor in
the stabilizer is \(\pm1\), and its identity component is the special
orthogonal group of the vector's orthogonal complement. Since the
derived subgroup contains the rotations, it acts nontrivially on
\(X_q\) for \(N\ge3\). For \(N\le2\), \(G_q\) is a torus.
The same complex cutoff follows from the general criterion in
\cite[Thm.~1.1]{vanRijn}.

The endpoint substitution here adapts Long's calculation on
\(\mathrm{SL}_2/N(T)\) \cite[Prop.~5.1]{Long}. The rotation recurrence
supplies the moments over the original characteristic-zero field.
It gives explicit witnesses there, as well as the exact cutoff for
their polynomial multipliers. Section~\ref{sec:cutoff} gives a simple-pole witness with a linear multiplier in every dimension \(N\ge3\).

\section{The trace and the two low dimensions}\label{sec:positive}

The action on \(X_q\) is transitive over an algebraic closure.
Scalar multiplication changes a nonzero value of \(q\) to any other
such value. In dimension at least two, an isometry taking one vector
to another of the same nonzero norm exists by extending an isometry
of their nondegenerate lines. Its determinant can be corrected by
a reflection in the orthogonal complement of the target vector.
In dimension one the scalar action alone is transitive.

The coordinate ring is a locally finite rational representation
of the connected reductive group \(G_q\). Complete reducibility
\cite[\S12l and Thm.~22.42]{Milne} gives the projection onto its trivial
isotypic part. This part is \(K\cdot1\) by geometric transitivity,
which proves existence and uniqueness of \(\Lq\). The trace commutes
with field extension. Indeed, the extended trace is still invariant
and normalized, and the same uniqueness applies over the larger
field. Invariance also implies \(\Lq(Df)=0\) for every infinitesimal
action \(D\).

We use the Laurent constant-term theorem of Duistermaat and van der
Kallen \cite[\S\S1, 3]{DvK}. If a nonzero complex Laurent polynomial
has zero constant term in every positive power, then the convex hull
of its support excludes the origin. This implication holds over any
characteristic-zero field. The finitely many coefficients generate
a finitely generated extension of \(\mathbb Q\), which embeds in
\(\mathbb C\) by choosing images for a transcendence basis and
extending algebraically. The embedding preserves the support and
all the constant-term identities. A linear functional strictly
positive on that support gives a lower bound \(m\delta\), for some
\(\delta>0\), on the weights of monomials in the \(m\)-th power.
If the least monomial weight of a fixed nonzero multiplier is \(b\),
the product has weights at least \(b+m\delta\). Hence its constant
term eventually vanishes. If either factor is zero the conclusion is
immediate.

When \(N=1\), write \(q=ax^2\). The ring is \(K[x,x^{-1}]\), and the
scalar action gives \(\Lq=\CT_x\) since each \(x^i\) has weight \(-i\) under pullback.
When \(N=2\), pass to a splitting field \(L/K\) of degree at most two
and write \(q=a uv\) in linear coordinates \(u,v\). Both \(u\) and \(v\)
are then units on the complement. The rotation and scalar tori act
on \(u^iv^j\) with character \(t^{i-j}s^{i+j}\), which is trivial
exactly for \(i=j=0\). Hence \(\Lq\otimes_K L=\CT_{u,v}\) on
\(L[u^{\pm1},v^{\pm1}]\). For \(f,h\) defined over \(K\), pure vanishing
extends to \(L\), and the eventual mixed vanishing over \(L\) descends
to \(K\) by injectivity. This proves the positive direction of
Theorem~\ref{thm:main}.

\section{A rank-two splitting and its moments}\label{sec:beta}

Assume \(N\ge3\) and set \(M=N-2\). Diagonalize \(q\) over \(K\) and write
\[
   q=A+B,\qquad A=a_1x_1^2+a_2x_2^2,\qquad
   B=\sum_{i=1}^M b_i z_i^2,\qquad S=\frac{B}{q}.
\]
All \(a_\alpha,b_i\) are nonzero. To compute the moments of \(S\), use the
infinitesimal rotations
\[
   D_{\alpha i}
   =b_i z_i\frac{\partial}{\partial x_\alpha}
    -a_\alpha x_\alpha\frac{\partial}{\partial z_i},
   \qquad \alpha=1,2,\quad 1\le i\le M.
\]
They preserve \(q\), and hence act on its localization. For \(j\ge1\),
the product rule gives
\begin{equation}\label{eq:rotation}
   \sum_{\alpha,i}D_{\alpha i}
   \left(S^{j-1}\frac{x_\alpha z_i}{q}\right)
     =2S^j-(M+2j-2)(1-S)S^{j-1}.
\end{equation}
Differentiating \(x_\alpha z_i\) contributes
\(2S^j-M(1-S)S^{j-1}\). For \(j>1\), differentiating \(S^{j-1}\)
contributes \(-2(j-1)AB S^{j-2}/q^2
=-2(j-1)(1-S)S^{j-1}\). That term is absent when \(j=1\).

Applying \(\Lq\) to \eqref{eq:rotation} yields
\[
   (M+2j)\Lq(S^j)=(M+2j-2)\Lq(S^{j-1}),
   \qquad \Lq(1)=1.
\]
It follows that \(\Lq(S^j)=M/(M+2j)\) for all \(j\ge0\), or
equivalently
\begin{equation}\label{eq:beta}
   \Lq(g(S))=M\int_0^1 t^{M-1}g(t^2)\,dt\qquad(g\in K[s]).
\end{equation}
For coefficients in \(K\), the integral denotes termwise polynomial
integration, defined by \(\int_0^1t^r\,dt=1/(r+1)\) and \(K\)-linearity.
Also, \(q^\ell g(S)\) has scalar pullback weight \(-2\ell\), so its trace is
zero whenever \BeginAccSupp{method=hex,unicode,ActualText=21130020226000200030}%
\(\ell \neq 0\)\EndAccSupp{}. This allows us to compute the trace of
any Laurent expression in \(q\) with polynomial coefficients in \(S\)
by applying \eqref{eq:beta} to its constant coefficient.

\section{The endpoint calculation and the witness}\label{sec:endpoint}

Put \(W=1-(1+q)^2 S\). For integers \(\alpha,\gamma\ge1\) and
\(\beta\ge0\), define
\[
 F_{\alpha,\beta,\gamma}=q^{-\alpha}(1+q)^\beta W^\gamma,\qquad
 C_{k,j}=M\int_0^1 w^{M+2j-1}(1-w^2)^k\,dw
 \quad(k,j\ge0).
\]
The constants \(C_{k,j}\) are positive rationals.

\begin{proposition}\label{prop:moments}
For \(m\ge1\), \(j\ge0\), and \(\ell\ge(\alpha-\gamma)m\),
\begin{equation}\label{eq:moments}
 \Lq(q^\ell S^jF_{\alpha,\beta,\gamma}^{\,m})
    =C_{\gamma m,j}\binom{\beta m-M-2j}{\alpha m-\ell}.
\end{equation}
Here \(\binom uv=[U^v](1+U)^u\), with value zero for \(v<0\). At
\(\ell=(\alpha-\gamma)m-1\), the left-hand side minus the binomial
expression is \(M(-2)^{\gamma m}/(\gamma m+1)\).
\end{proposition}

\begin{proof}
Let \(U\) be the formal variable for \(q\), and set \(T=1+U\),
\(k=\gamma m\), and \(n=\alpha m-\ell\).
Scalar weights and \eqref{eq:beta} give
\[
 \begin{aligned}
 \Lq(q^\ell S^jF_{\alpha,\beta,\gamma}^{\,m})
 &= [U^n]\,T^{\beta m}M\int_0^1 t^{M+2j-1}(1-T^2t^2)^k\,dt\\
 &= [U^n]\,T^{\beta m-M-2j}J(T),\\
 J(T)&=M\int_0^T w^{M+2j-1}(1-w^2)^k\,dw .
 \end{aligned}
\]
The substitution \(w=Tt\) is valid term by term.
The derivative \(J'(T)\) has initial term \(M(-2)^k(T-1)^k\) at
\(T=1\). Thus \(J(1+U)-J(1)\) starts with
\(M(-2)^k U^{k+1}/(k+1)\). The factor \(T^{\beta m-M-2j}\)
has constant coefficient \(1\) at \(U=0\), so the error first
appears at \(n=k+1\). For \(n\le k\) the retained constant
\(J(1)=C_{k,j}\) gives \eqref{eq:moments}.
\end{proof}

Take
\begin{equation}\label{eq:uniform}
 F=F_{M,M,M+1}=\left(\frac{1+q}{q}\right)^M W^{M+1}.
\end{equation}
With \(j=0\), the upper index in \eqref{eq:moments} is \(Mm-M\).
The choices \(\ell=0,M\) give, respectively,
\begin{equation}\label{eq:witness}
 \Lq(F^m)=0,\qquad \Lq(q^M F^m)=C_{(M+1)m,0}.
\end{equation}
For the double-pole ternary phase
\(F_0=F_{1,1,1}=(1+q)(q-(1+q)^2B)/q^2\), the same
calculation gives
\begin{equation}\label{eq:double-pole-ternary}
   \Lq(F_0^m)=0,\qquad
   \Lq(qF_0^m)=\int_0^1 (1-w^2)^m\,dw\ne0 .
\end{equation}

To check the power assertion, work over an algebraic closure.
Along the punctured \(x_1\)-axis, \(W=1\), and \(1+q\) has a simple
zero at a point with \(q=-1\). The restriction of
\(F_{\alpha,\beta,\gamma}\) there has vanishing order \(\beta\).
At a point with \(q=1\) and \(B=1/4\), \(W=0\) and \(dW=-4\,dB\).
One can fix \(A=3/4\) and vary just \(z_1\) through a nonzero root of
\(b_1z_1^2=1/4\), so \(W\) has a simple zero along that line.
The restriction of \(F_{\alpha,\beta,\gamma}\) has order \(\gamma\)
there. A unit restricts to a unit on both lines where \(q\ne0\).
Any proper power up to a unit therefore has exponent dividing
both \(\beta\) and \(\gamma\). For \(F\) these are \(M,M+1\),
and for \(F_0\) they are \(1,1\). This completes
Theorem~\ref{thm:main}.

The divisor \(q=0\) is geometrically irreducible since a reducible
quadratic has rank at most two. The numerator of \(W\) is \(-B\)
modulo \(q\), so \(W\) has a simple pole there. The pole order of
\(F_{\alpha,\beta,\gamma}\) is \(\alpha+\gamma\). This gives
\(2M+1\) for \(F\) and two for the ternary \(F_0\).

\begin{corollary}\label{cor:scalar-extension}
For quadratic complements the Mathieu--Zhao property of the trace
kernel is invariant under every field extension. When it fails,
the same phase and multiplier witness the failure over the
extension.
\end{corollary}

\begin{proof}
Dimension and nondegeneracy are unchanged by extension. The trace
commutes with scalar extension and the marked moments in
\eqref{eq:witness} are nonzero rational numbers.
\end{proof}

\section{The least degree of a detecting multiplier}\label{sec:cutoff}

\begin{proposition}\label{prop:average}
For a phase \(G\) invariant under the block isometries
\(O(A)\times O(B)\), every regular multiplier \(h\) has a block
average \(\pi h\in K[q,q^{-1},S]\) such that
\begin{equation}\label{eq:average}
 \Lq(hG^m)=\Lq((\pi h)G^m)\qquad(m\ge1).
\end{equation}
If \(h\) is polynomial of degree at most \(D\), the average is a
linear combination of \(q^\ell S^j=q^{\ell-j}B^j\) with
\(0\le j\le\ell\le\lfloor D/2\rfloor\).
\end{proposition}

\begin{proof}
Block isometries preserve \(\Lq\) by uniqueness, since they normalize
the rotations and commute with scalars. For a polynomial \(h\), take
its Reynolds projection in the space of polynomials of degree at
most \(\deg h\). Complete reducibility for the identity component,
followed by averaging over the finite component group, gives this
projection \cite[Cor.~22.43]{Milne}. The linear functional
\(h\mapsto\Lq(hG^m)\) is block invariant, which proves \eqref{eq:average}.
For \(h=q^{-r}p\) with \(p\) polynomial, use the same projection on
\(q^{-r}\) times the space of polynomials of degree at most \(\deg p\).

The polynomial invariants of the block group are \(K[A,B]\).
Over an algebraic closure choose unit vectors \(v_A,v_B\) in the two
blocks. Every pair on \(AB\ne0\) is equivalent under block isometries
to \((s v_A,t v_B)\), with \(s^2=A,\ t^2=B\).
An invariant polynomial restricts to an even polynomial in each of
\(s,t\), by the sign symmetries. Thus it is a polynomial in \(A,B\)
on a dense locus. Algebraic independence of \(A,B\) gives descent of
its coefficients to \(K\). The degree filtration is preserved, and
rewriting \(A=q-B\) gives the stated monomials.
\end{proof}

\begin{theorem}\label{thm:cutoff}
For the phase \(F\) in \eqref{eq:uniform} and the double-pole ternary
phase \(F_0\), the least degree of a polynomial multiplier detecting
infinitely many orders is \(2M\). For every integer \(0\le D<2M\),
the least positive \(m_0\) for which all polynomial multipliers of
degree at most \(D\) vanish at every order \(m\ge m_0\) is
\[
 m_0=1+\left\lceil\frac{2\lfloor D/2\rfloor}{M}\right\rceil .
\]
\end{theorem}

\begin{proof}
Set \(J=\lfloor D/2\rfloor\). By \eqref{eq:average} it suffices to
consider \(q^\ell S^j\) with \(0\le j\le\ell\le J\).
In \eqref{eq:moments}, the upper index \(Mm-M-2j\) is
nonnegative for \(m\ge m_0\). The lower index \(Mm-\ell\) exceeds
it by \(M+2j-\ell>0\). This proves the cutoff. If \(J>0\), take
\(h=B^J=q^J S^J\) at \(m=\lceil2J/M\rceil\). The upper index is
strictly negative and the lower one is positive, so the moment is
nonzero. For \(J=0\), the claimed cutoff is already \(1\).
Finally \(q^M\) has degree \(2M\) and detects all orders by
\eqref{eq:witness}, or by \eqref{eq:double-pole-ternary} for \(F_0\).
\end{proof}

For example, for the uniform phase in dimension five, a multiplier
needs degree at least six to detect infinitely many orders. All
polynomial multipliers of degree at most five vanish from order
three, and \(B^2\) detects the second order.

\begin{proposition}[A simple pole and a linear multiplier]\label{prop:linear}
Let \(N\ge3\). After scaling \(q\) by a nonzero constant, write
\(q=x^2+A+B\) with orthogonal summands and \(\operatorname{rank}A=2\).
The function
\begin{equation}\label{eq:linear-phase}
             p=\frac{(1+x)(1+2x-A)}q
\end{equation}
has a simple pole and is geometrically nonpower up to units. For every \(m\ge1\),
\[
 \Lq(p^m)=0,\qquad
 \Lq(xp^m)=\frac{2^m(3/2)_m}{(m+1)(N/2)_m}\ne0 ,
\]
where \((a)_m\) is the rising factorial. Pole order one and multiplier
degree one are both minimal among witnesses.
\end{proposition}

\begin{proof}
Scaling \(q\) leaves the action and trace unchanged. For \(k,j\ge0\),
\[
          \Lq\left(\frac{x^{2k}A^j}{q^{k+j}}\right)
              =\frac{(1/2)_k\,j!}{(N/2)_{k+j}}.
\]
Indeed over \(\overline K\) one can scale the coordinates in \(A,B\)
to reduce to the standard form with \(x\) fixed. By trace
compatibility, its moments can be computed on the real unit sphere
and transferred through the standard form over \(\mathbb Q\).
A Gaussian with density proportional to \(e^{-q}\) gives the
independent moments \((1/2)_k\) for \(x^{2k}\) and \(j!\) for
the \(j\)-th power of a two-coordinate squared norm.
Polar integration divides their product by the radial moment
\((N/2)_{k+j}\).

For \(\ell=0,1\), scalar averaging keeps total degree \(2m\) in
\(x^\ell(1+x)^m(1+2x-A)^m\). Expand the last factor in \(A\),
with \(k\) the exponent of \(1+2x\). By the moments above,
\(\Lq(x^\ell p^m)\) is
\[
 \frac{(-1)^m m!}{(N/2)_m}\,
 \CT_x\left[x^\ell(1+x)^m\sum_{k=0}^m(-1)^k\binom{2k}k
                         \left(\frac{1+2x}{4x^2}\right)^k\right].
\]
The infinite binomial series at \(x=\infty\) simplifies to
\[
 \sum_{k\ge0}(-1)^k\binom{2k}k\left(\frac{1+2x}{4x^2}\right)^k
     =\left(1+\frac{1+2x}{x^2}\right)^{-1/2}
     =\frac{x}{x+1}.
\]
Multiplying this by \(x^\ell(1+x)^m\) gives
\(x^{\ell+1}(x+1)^{m-1}\), whose constant coefficient is zero.
For \(\ell=0\), all omitted terms have negative degree.
For \(\ell=1\), only the term \(k=m+1\) contributes to the
constant coefficient of the omitted tail. Its coefficient is
\((-1)^{m+1}2^{-(m+1)}\binom{2m+2}{m+1}\). Subtracting it gives the formula.

The numerator has value \(1\) at the origin and \(q\) is
geometrically irreducible, so the pole has order one. On the
\(x\)-axis at \(x=-1\) the numerator has a simple zero with \(q\ne0\).
This excludes a proper power up to a unit.
A pure polynomial phase \(f\) has zero constant term. Thus if \(h=g/q^s\)
with \(g\) polynomial, scalar invariance kills \(\Lq(hf^m)\)
once \(m>2s\). A constant multiplier gives
zero at every order by purity. This proves the two lower bounds.
\end{proof}

\subsection*{The minimum numerator degree}

\begin{proposition}[Quadratic numerators]\label{prop:quadratic-numerator}
Let \(f=P/q\) with \(\deg P\le2\), and write the quadratic part as
\(P_2(v)=b(v,Tv)\), where \(b\) is the symmetric bilinear form of \(q\)
and \(T\) is self-adjoint. Then \(f\) is pure if and only if \(T\) is
nilpotent. The first \(N\) pure moments suffice to test this condition.
Every such pure \(f\) is contracted by a one-parameter subgroup over \(K\).
Consequently, the least numerator degree of any witness \(P/q^s\) is
three for \(N\ge3\). The phase \eqref{eq:linear-phase} attains it
together with the other two minima.
\end{proposition}

\begin{proof}
The scalar weight of \(P_2/q\) is zero and all lower terms have
positive weight under pullback. Thus \(\Lq(f^m)=\Lq((P_2/q)^m)\).
The Gaussian quadratic-form calculation
\cite[Thms.~1--2]{Lancaster}, with the radial moments removed, gives
\[
 \sum_{m\ge0}\frac{(N/2)_m}{m!}\Lq\bigl((P_2/q)^m\bigr)t^m
        =\det(I-tT)^{-1/2}.
\]
For the standard form over \(\mathbb R\), this follows by diagonalizing
\(T\) and integrating the independent Gaussian coordinates.
Each coefficient is a polynomial over \(\mathbb Q\) in the entries
of a symmetric \(T\), so the identity holds for every standard
form after scalar extension. Splitting \(q\) over \(\overline K\)
and using trace compatibility proves it over \(K\).
Since the determinant is a polynomial of degree at most \(N\),
vanishing of the first \(N\) moments forces it to be \(1\).
This is equivalent to nilpotence.

For a nilpotent \(T\), choose a longest chain \(v,Tv,\ldots,T^{r-1}v\)
with \BeginAccSupp{method=hex,unicode,ActualText=00631D63208B20810020226000200030}%
\(c_{r-1} \neq 0\)\EndAccSupp{}, where \(c_i=b(v,T^iv)\). Such a vector
exists since \(b(v,T^{r-1}v)\) is a nonzero quadratic form.
Set
\(d(z)=\sum_{i=0}^{r-1}(c_{r-1-i}/c_{r-1})z^i\) and choose
\(p(z)=d(z)^{-1/2}\bmod z^r\). Replacing \(v\) by \(p(T)v\)
makes its chain pairings antidiagonal, since the new \(c_i\)
is \(c_{r-1}[z^{r-1-i}]d(z)p(z)^2\).
This block is nondegenerate, so its orthogonal complement is
\(T\)-stable and the construction repeats there. Assigning
weight \(2i-r+1\) to \(T^iv\) in each normalized block defines
a cocharacter in \(\SO(q)\) and gives \(T\) weight two under
conjugation. Combine it with scalar scaling of sufficiently large
positive weight to contract the lower terms of \(f\) as well.
The resulting positive weights force eventual marked vanishing
for each fixed multiplier.

A pure polynomial phase contracts by scalar scaling. If \(s\ge2\)
and \(\deg P\le2\), all scalar pullback weights of \(P/q^s\)
are positive. Thus numerators of degree at most two give no
witness, and Proposition~\ref{prop:linear} gives degree three.
\end{proof}

The bound of \(N\) moments is sharp across forms. On a rational
basis \(e_0,\ldots,e_{N-1}\) with \(b(e_i,e_j)=1\) if \(i+j=N-1\)
and zero otherwise, the cyclic shift \(Te_i=e_{i+1\bmod N}\)
is self-adjoint and has \(\det(I-tT)=1-t^N\).
The first \(N-1\) moments vanish and the \(N\)-th is nonzero.

\section{Finite tests for eventual marked vanishing}\label{sec:tail}

Even above the degree threshold, terms of a multiplier can cancel.
The following test accounts for those cancellations.

\begin{proposition}\label{prop:tail}
Let \(F\) be as in \eqref{eq:uniform}, put \(\gamma=M+1\), and
write \(\pi h=\sum_{\ell,j}c_{\ell,j}q^\ell S^j\) for a fixed
regular multiplier \(h\). Put \(a=M/2\). For all sufficiently large \(m\),
\[
  \Lq(hF^m)=C_{\gamma m,0}R_h(m),\qquad
  R_h(X)=
    \sum_{\ell\ge M+2j} c_{\ell,j}
    \frac{(a)_j}{(a+\gamma X+1)_j}
    \binom{MX-M-2j}{\ell-M-2j}.
\]
Here \((u)_j\) is the rising factorial, with \((u)_0=1\), and the
binomial in \(R_h\) is a polynomial in \(X\).
The marked moments eventually vanish exactly when \(R_h=0\)
as a rational function. Otherwise they are nonzero at every
sufficiently large order.
\end{proposition}

\begin{proof}
The finite support of \(\pi h\) lies in the range of
\eqref{eq:moments} once \(m\) is large. The upper indices are then
nonnegative. Terms with \(\ell<M+2j\) vanish, and for the other terms
one can use the complementary binomial index \(\ell-M-2j\).
Integration of the derivative of \(w^{M+2j}(1-w^2)^{k+1}\) gives
\[
 (M+2j)C_{k,j}=(M+2j+2k+2)C_{k,j+1}.
\]
Consequently \(C_{k,j}/C_{k,0}=(a)_j/(a+k+1)_j\).
This proves the formula. The constants \(C_{\gamma m,0}\) are
nonzero and a nonzero rational function has only finitely many zeros.
\end{proof}

The block average needed in the test can be found by linear algebra.
On \(q^{-r}\) times the polynomials of degree at most \(D\), where
\(r\) clears the denominator of \(h\), take the quotient by the images
of the block rotation derivations and of one coordinate reflection
minus the identity in each block. The rotation images remove the
nontrivial simple summands for the identity component. The two
reflection differences remove the remaining nontrivial components
of the finite group. The unique invariant representative in the
quotient is \(\pi h\). Clearing denominators in \(R_h\) then gives
a polynomial identity test over \(K\).

For the uniform ternary phase \(F=F_{1,1,2}\), the multiplier
\(4q^4S+15q^3S-q\) has a nonzero first moment, yet its marked moments
vanish for all \(m\ge3\). Its rational test is
\((4(X-3)+15)/(4X+3)-1=0\), with the cancellation at \(m=3\)
given directly by \eqref{eq:moments}.

\subsection*{One order suffices for all multipliers}

\begin{theorem}\label{thm:all-multipliers}
Let \(f=p/q^a\) be nonzero and regular on \(X_q\), with \(a\ge0\), and let \(D\)
be the degree of the squarefree part of \(qp\). There are regular
multipliers \(h_1,\ldots,h_r\), with \(r\le D^N\), and an integer
\(m_0\ge1\) such that for every \(m\ge m_0\),
eventual vanishing of \(\Lq(hf^j)\) for every fixed regular \(h\)
is equivalent to
\[
                         \Lq(h_i f^m)=0\qquad(1\le i\le r).
\]
For each fixed \(h\), the marked sequence \(\Lq(h f^m)\) satisfies a
polynomial recurrence of order at most \(r\) for all sufficiently
large \(m\). The multipliers, test order and recurrences are computable
over finitely generated coefficient fields presented over \(\mathbb Q\).
Purity is decidable by the recurrence for \(h=1\).
\end{theorem}

\begin{proof}
Work over the coefficient field \(K_0\) generated by \(q,f\) over
\(\mathbb Q\), adjoining the coefficients of \(h\) for a fixed-pair
calculation if needed. For the all-multiplier test, scalar compatibility
and linearity suffice to pass to \(K\). Extension of coefficients
also preserves \(r\), since \(H\) below is a quotient of vector spaces
defined by linear operators.

\emph{Integration by parts from invariance.}
In diagonal coordinates write \(q=\sum_i a_i v_i^2\).
Put \(E=\sum_j v_j\partial_j\) and
\(R_{ji}=a_jv_j\partial_i-a_iv_i\partial_j\).
Scalar and rotation invariance give \(\Lq(Eg)=\Lq(R_{ji}g)=0\).
For every regular \(g\),
\[
 \partial_i g-\frac N2\frac{\partial_i q}{q}g
    =\sum_j R_{ji}(v_jg/q)+E(a_i v_i g/q).
\]
Thus the trace annihilates the left side. The identity follows by
expanding both terms and using \(R_{ji}q=0\) and \(E q=2q\).

\emph{The exponent shift.}
Let \(L=K_0(\nu)\), let \(\Delta\) be the squarefree part of \(qp\), and set
\[
 R=L[v,\Delta^{-1}],\qquad
 D_i(\nu)=\partial_i+\nu\frac{\partial_i f}{f}
                         -\frac N2\frac{\partial_i q}{q},
 \qquad H=R\big/\sum_i D_i(\nu)R .
\]
The operators commute. The quotient \(H\) is the top twisted de Rham
cohomology, with the top form identified with its coefficient.
An element \(g(\nu,v)\) represents the sequence
\(\Lq(f^m g(m,v))\) modulo eventual equality. For large \(m\),
specialization avoids the finitely many parameter poles and \(f^m\)
clears the powers of \(f^{-1}\).
In particular, each \(D_i(\nu)b\) represents the zero sequence:
\(f^mD_i(m)b(m)=D_i(0)(f^m b(m))\), whose trace vanishes by the
identity above. Multiplication by \(L\) on these sequences means
evaluation of the coefficient at \(m\) for large \(m\).

The map \(T[g(\nu,v)]=[f g(\nu+1,v)]\) acts on \(H\), since
\(D_i(\nu)(f b(\nu+1))=f(D_i(\nu+1)b(\nu+1))\).
It is invertible, with inverse given by shifting back and multiplying
by \(f^{-1}\). It shifts scalar coefficients by \(\nu\mapsto\nu+1\)
and shifts the associated sequences by \(m\mapsto m+1\).
This is the usual exponent shift of the algebraic Mellin transform
\cite[\S1]{LS}.

\emph{The size of the quotient.}
Suppose \(g_1,\ldots,g_s\) have independent classes in \(H\). Then all
\(D(\nu)^\alpha g_i\) are linearly independent in \(R\).
Indeed, take a relation and choose a monomial \(D(\nu)^\beta\) of
least total degree with a nonzero coefficient. Multiply the relation
by \(v^\beta\), commute the coordinates to the right using
\([D_i(\nu),v_j]=\delta_{ij}\), and reduce modulo \(\sum_iD_i(\nu)R\).
Only the coefficients of \(D(\nu)^\beta\) survive, with common factor
\((-1)^{|\beta|}\beta!\). This contradicts independence of the classes.

Write all the \(g_i\) over one denominator \(\Delta^b\) with numerator
degrees at most \(C\). The polynomial
\(\Delta(D_i(\nu)-\partial_i)\) has degree at most \(D-1\), so each
application of \(D_i(\nu)\) increases the denominator power by at most
one and the numerator degree by at most \(D-1\) in that representation.
For \(|\alpha|\le t\), putting every \(D(\nu)^\alpha g_i\) over
\(\Delta^{b+t}\) gives numerator degrees at most \(C+Dt\). Hence
\[
 s\binom{N+t}{N}\le \binom{N+C+Dt}{N}.
\]
Taking leading terms gives \(s\le D^N\), so \(r=\dim_L H\le D^N\).

\emph{Testing at one order.}
Apply a common power of \(T\) to any basis to clear every
\(f\)-denominator. Expand the resulting representatives as finite
\(L\)-linear combinations of regular functions over \(K_0\).
These functions span \(H\), so select \(h_1,\ldots,h_r\) from them.
In this basis write \(T[h_i]=\sum_j A_{ij}(\nu)[h_j]\).
Invertibility of \(T\) makes \(A\) invertible over \(L\). Therefore the
moment vector \(u_m=(\Lq(h_i f^m))_{i=1}^r\) satisfies
\(u_{m+1}=A(m)u_m\) beyond the poles and specialization cutoffs
for these finitely many identities. Increase
the cutoff so the determinant is nonzero there. The vector vanishes
eventually exactly when it is zero at any one order beyond the
cutoff. Since the classes \([h_i]\) span \(H\), eventual equality shows
that this is equivalent to eventual vanishing for every fixed \(h\).

For a fixed \(h\), a dependence of the \(r+1\) classes
\([h],[fh],\ldots,[f^r h]\) gives the scalar recurrence. Clear
denominators and drop unused endpoint shifts. Beyond the roots of
the endpoint coefficients and the specialization cutoff, a zero
block of length equal to the order propagates in both directions.
For order zero the tail vanishes automatically. For purity check
this tail and all preceding positive orders.

\emph{Computing the test.}
Let \(W_L\) be the Weyl algebra and put
\(\theta_i=D_i(\nu)-\partial_i\). The cyclic presentation
\(W_L/\sum_i W_L\Delta(\partial_i-\theta_i)\) restricts on
\(\Delta\ne0\) to the rank-one connection in which the generator
maps to \(1\) and \(\partial_i\) acts as \(D_i(\nu)\).
Holonomicity on that open set suffices for
\cite[Algorithm~3]{OTW}, which gives a holonomic cyclic presentation
of \(R\) on affine space. Its generator is a known power of
\(\Delta^{-1}\). Taking degree zero of integration against
\(W_L/\sum_i\partial_i W_L\) computes \(H\) by
\cite[Procedure~1.4]{OT}. Evaluating the resulting Weyl operators
on the generator gives rational representatives.

The coordinates of a class in the computed basis, together with
a certificate \(\sum_i D_i(\nu)b_i\) for the relation, are found by
increasing degree and denominator bounds and solving linear systems.
If the \(b_i\) have denominator \(\Delta^b\) apart from parameter
poles, then \(m\ge b\) clears their \(f\)-poles because \(\Delta^b\)
divides \((qp)^b\). Avoid the parameter poles and the roots of
the recurrence endpoints, or of the determinant for the matrix
test. A nonzero rational coordinate polynomial of each coefficient
to be avoided gives a bound on its integer roots.
Each needed moment is computed by scalar weight extraction and
finite-dimensional projection to the invariants.
\end{proof}

For \(f=q\) the list is empty. Indeed, for \(g\) homogeneous of scalar
degree \(k\), one has
\(\sum_i D_i(\nu)(v_i g)=(k+2\nu)g\). Thus every homogeneous term
represents zero in \(H\).

\section{Pole order and another witness}\label{sec:poles}

\begin{proposition}\label{prop:product}
Within the family \(F_{\alpha,\beta,\gamma}\) with \(\gamma\ge\alpha\),
purity holds exactly when \(\beta\ge M\) and \(\alpha\ge\beta\).
For a pure phase in this family, there exists a regular multiplier
detecting infinitely many orders exactly when \(\alpha=\beta\)
or \(\alpha=\gamma\). The least pole order among the geometrically
nonpower witnesses in this family is two for \(M=1\) and
\(2M+1\) for \(M\ge2\).
\end{proposition}

\begin{proof}
Set \(\ell=j=0\) in \eqref{eq:moments}. If \(\beta<M\), the
upper index at \(m=1\) is negative and the coefficient is nonzero.
For \(\beta\ge M\), purity requires and follows from
\(\alpha\ge\beta\). If \(\alpha=\beta\), \(q^M\) detects every order.
If \(\gamma>\alpha>\beta\), every term of an averaged regular
multiplier eventually falls within the range of \eqref{eq:moments}
and has lower index above the nonnegative upper one.
For \(\gamma=\alpha>\beta\), \(q^{-1}\) picks the first coefficient
past that range, so its moment is exactly
\(M(-2)^{\alpha m}/(\alpha m+1)\) at every order. In this case all
polynomial multipliers eventually vanish, since their averaged terms
have \(\ell\ge0\).

For a pure phase, \(\gamma\ge\alpha\ge\beta\ge M\), so its pole
order is at least \(2M\). Equality forces all three exponents to
be \(M\). This gives the ternary phase for \(M=1\), and a proper
power for \(M\ge2\). The phase in \eqref{eq:uniform} attains the next
integer \(2M+1\).
\end{proof}

A polynomial perturbation gives pole order \(2M\) in dimensions at
least six, with the same minimum multiplier degree.

\begin{proposition}\label{prop:perturb}
For \(M\ge4\), the phase
\[
   F_*=F_{M,M,M}\bigl(1+B(M-1+Mq)\bigr)
\]
is pure, geometrically nonpower up to a unit, and has pole order
\(2M\). The multiplier \(q^M\) detects every order, and \(2M\) is the
least polynomial degree detecting infinitely many orders.
\end{proposition}

\begin{proof}
In the \(m\)-th power of the added factor the monomials are
\(B^j q^r=q^{j+r}S^j\), with \(0\le r\le j\le m\), and their
coefficients are \(\binom mj\binom jr(M-1)^{j-r}M^r\).
For \(m\ge2\), the upper index \(Mm-M-2j\) in \eqref{eq:moments}
is nonnegative, since it is at least \((M-2)m-M\).
The pure lower index exceeds it by \(M+j-r\).
For multiplier \(q^M\) the difference is \(j-r\), so precisely
the terms with \(j=r\) contribute, all positively. At \(m=1\)
the two added pure terms cancel because
\[
  (M-1)\binom{-2}{M-1}+M\binom{-2}{M-2}=0.
\]
Both added terms have negative lower index for the \(q^M\)-marked
moment at \(m=1\), leaving \(C_{M,0}\).

Modulo \(q\), the added factor has constant term \(1\), so the pole
order stays \(2M\). Over an algebraic closure it has a simple zero
on the smooth norm level \(q=1\) at a point with \(B=-1/(2M-1)\).
Indeed \(A\) and \(B\) are nonzero there, so their differentials are
independent and \(dB\) is nonzero on the tangent space to \(q=1\).
The added factor has differential \((2M-1)dB\) on that tangent
space, and the base phase is nonzero at the point. The resulting
simple zero excludes a proper power up to a unit.

For a polynomial multiplier of degree \(D<2M\), its averaged terms
are \(q^\ell S^{j_0}\) with \(j_0\le\ell\le\lfloor D/2\rfloor\).
Together with \(B^j q^r\) in the power expansion this makes the
lower index exceed the upper one by \(M+2j_0-\ell+j-r>0\).
The upper index is nonnegative once
\((M-2)m\ge M+2\lfloor D/2\rfloor\). Thus every such multiplier
eventually vanishes, while \(q^M\) detects all orders.
\renewcommand{\qedsymbol}{}%
\end{proof}

\section{Instability and eventual marked vanishing}\label{sec:nullcone}

Let \(\mathcal P\) be the pure phases in \(\mathcal O(X_q)\), and let
\(\mathcal E\subseteq\mathcal P\) consist of those \(f\) for which
\(\Lq(h f^m)=0\) for all sufficiently large \(m\), for each fixed
regular \(h\). The cutoff may depend on \(h\).
Let \(\mathcal N\) be the geometric nullcone on the same ring.
Thus \(f\in\mathcal N\) if \(0\) belongs to the
\(G_q(\overline K)\)-orbit closure of \(f\) in a finite-dimensional
rational \(G_{q,\overline K}\)-module containing it. This condition
is independent of the module, since linear subspaces in a larger
module are closed.

\begin{lemma}[Instability implies eventual vanishing]\label{lem:unstable}
One has \(\mathcal N\subseteq\mathcal E\). If a destabilizing
one-parameter subgroup gives a nonzero \(f\) least weight
\(\delta>0\) and a nonzero \(h\) least weight \(b\), the marked
moment vanishes whenever \(m\delta+b>0\).
\end{lemma}

\begin{proof}
Over \(\overline K\), the affine Hilbert--Mumford criterion
supplies a one-parameter subgroup taking
a nonzero \(f\in\mathcal N\) to zero \cite[p.~1]{Kempf}.
All its weights on \(f\) are then positive. Every weight in \(h f^m\)
is at least \(b+m\delta\), and trace invariance kills nonzero weights.
For \(h=1\) this gives purity at every positive order. Scalar extension
preserves the trace, so these equalities descend to \(K\).
The same weight argument appears in Long's instability lemma
\cite[Lem.~2.1]{Long}.
The cases \(f=0\) or \(h=0\) are immediate.
\end{proof}

\begin{corollary}\label{cor:nullcone}
For \(N\le2\), \(\mathcal N=\mathcal E=\mathcal P\).
For \(N\ge3\), there are strict inclusions
\[
             \mathcal N\subsetneq\mathcal E\subsetneq\mathcal P.
\]
Both differences contain explicit phases that are geometrically nonpower
up to units.
\end{corollary}

\begin{proof}
In dimensions one and two, the Laurent constant-term criterion in
Section~\ref{sec:positive} separates the support of every nonzero
pure phase from the origin over \(\overline K\). A separating
integral covector gives a destabilizing cocharacter. In dimension
two the weight map \((i,j)\mapsto(j-i,-i-j)\) is invertible over
\(\mathbb Q\), so a separating covector for the Laurent exponents
gives one for the \(G_q\)-weights after clearing denominators.
This proves \(\mathcal P\subseteq\mathcal N\) there.

For \(N\ge3\), \eqref{eq:witness} gives a pure phase outside
\(\mathcal E\). For the other strict inclusion take
\[
             G=F_{M+1,M,2M+1}.
\]
The exponents \(M,2M+1\) are coprime, so the two vanishing orders
in Section~\ref{sec:endpoint} exclude powers up to units.
The pure binomial coefficient in \eqref{eq:moments} is zero at
every positive order. By \eqref{eq:average}, it suffices for eventual
vanishing to consider each term \(q^\ell S^j\) of the averaged
multiplier. For fixed \(\ell,j\) and large \(m\), this term is in
the range of \eqref{eq:moments} and its lower index exceeds the
nonnegative upper index by \(m+M+2j-\ell>0\). Thus \(G\in\mathcal E\).

To see that \(G\) is outside the nullcone, put
\(L_\ell(f)=\Lq(q^\ell f)\) and \(d=4M+1\).
For the pullback action \((g,s)\cdot f(v)=f(s^{-1}g^{-1}v)\),
one has \(L_\ell((g,s)\cdot f)=s^{2\ell}L_\ell(f)\).
Hence
\[
           L_{M+1}(f)^d L_{-d}(f)^{M+1}
\]
is a homogeneous invariant polynomial on each finite-dimensional
module. On \(G\), the two linear factors are the traces of the
lowest and highest Laurent coefficients, respectively:
\[
         L_{M+1}(G)=\Lq((1-S)^{2M+1}), \qquad
         L_{-d}(G)=-\Lq(S^{2M+1}).
\]
Both are nonzero by \eqref{eq:beta}. The invariant is therefore
nonzero on \(G\) and zero at the origin, proving
\(G\notin\mathcal N\).
\end{proof}

\subsection*{Angular endpoints and affine phases}

Write \(u\) for the Laurent variable \(q\) and put \(a_0=M/2\),
so that on the block-invariant ring the trace is
\[
   a_0\CT_u\int_0^1 S^{a_0-1} f(u,S)\,dS.
\]
This is termwise integration as in \eqref{eq:beta}.
Call a nonzero Laurent polynomial \emph{one-sided} if all its
exponents are strictly positive or all are strictly negative.

\begin{proposition}[An angular endpoint test]\label{prop:angular-endpoints}
Suppose \(f\in K[q,q^{-1},S]\) has eventual marked vanishing against
every fixed regular multiplier. Then \(f(u,1)\) is zero or one-sided.
If \(N\) is even, the same holds for \(f(u,0)\).
\end{proposition}

\begin{proof}
For each \(g\in K[u,u^{-1}]\), integration of
\(\partial_S(S^{a_0}f^m)\) gives
\[
 \CT_u\bigl(g f(u,1)^m\bigr)=
 \Lq(g f^m)+\frac{m}{a_0}\Lq\bigl(g S(\partial_S f)f^{m-1}\bigr).
\]
This is valid termwise, also for half-integral \(a_0\).
Both traces eventually vanish. In particular, a nonzero endpoint
has zero constant term at all sufficiently high powers. A fixed
high power therefore has zero constant term at every positive
power. The Laurent criterion of Section~\ref{sec:positive} shows
that its support, and hence the endpoint support, is one-sided.

When \(N\) is even, \(a_0\) is a positive integer. Integrate
\(S^{a_0-1}\partial_S^{a_0}(f^m)\) by parts \(a_0\) times.
After multiplication by \(g\) and extraction of the constant term,
the integral eventually vanishes. Indeed the derivative is a
finite sum of powers \(f^{m-i}\) times fixed regular multipliers
and polynomial coefficients in \(m\). The terms at \(S=1\)
also eventually vanish, since the upper endpoint is zero or
one-sided and the derivatives give its powers with fixed Laurent
multipliers. At \(S=0\) only the term with \(a_0-1\) derivatives
on \(S^{a_0-1}\) remains, a nonzero constant times
\(\CT_u(g f(u,0)^m)\). Apply the same Laurent criterion.
\end{proof}

\begin{corollary}[Affine angular phases]\label{cor:affine-angular}
For \(N\ge3\), let \(f\in K[q,q^{-1},S]\) be affine in \(S\).
Then \(f\) has eventual marked vanishing against every fixed regular
multiplier exactly when \(f=0\) or its Laurent powers of \(q\) all
have the same strict sign.
\end{corollary}

\begin{proof}
One-sided powers suffice by scalar weights. For necessity write
\(a=f(u,0)\), \(b=f(u,1)\) and \(f=a+(b-a)S\).
Proposition~\ref{prop:angular-endpoints} shows that \(b\) is zero
or one-sided. If \(b=0\), then the unmarked moments are nonzero beta
factors times \(\CT_u(a^m)\), so eventual vanishing forces \(a\)
to be zero or one-sided. Otherwise invert \(u\) if necessary so
\(b\) has strictly positive powers. If \(a\) has only nonnegative
powers, the constant-term integral is a nonzero beta factor
times \(a(0)^m\). Eventual vanishing gives \(a(0)=0\), as required.
We exclude the case that \(a\) has negative powers.

Put \(I_m=a_0\int_0^1 S^{a_0-1} f^m\,dS\). The upper endpoint
identity before taking constant terms gives
\[
 (a_0+m)I_m=a_0 b^m+ma I_{m-1}.
\]
Multiplying by \((a_0+1)_{m-1}/m!\) and summing, with \(I_0=1\),
yields
\[
             \sum_{m\ge0}\frac{(a_0+1)_m}{m!}I_m z^m
                    =\frac{(1-z b)^{-a_0}}{1-z a}.
\]
Hence for each integer \(\ell\ge0\) the series
\(C_\ell(z)=\CT_u\bigl(u^\ell(1-z b)^{-a_0}/(1-z a)\bigr)\)
is a polynomial in \(z\) if all fixed multipliers eventually vanish.

Embed the finitely generated coefficient field in \(\mathbb C\).
Write \(a=u^{-d}A(u)\) with \(d\ge1\) and \(A(0)\ne0\), and set
\(P(u,z)=u^d-zA(u)\). For small nonzero \(z\), its \(d\) roots
\(u_i\) near zero give
\[
 C_\ell(z)=\sum_{i=1}^{d} u_i^\ell w_i,\qquad
 w_i=\frac{u_i^{d-1}(1-zb(u_i))^{-a_0}}{\partial_u P(u_i,z)}.
\]
Fix a small circle around \(u=0\). For small \(z\) the defining
series converges uniformly on it and Rouché's theorem gives \(d\)
roots inside. The branch of \((1-zb)^{-a_0}\) is holomorphic on
the disk, and the factor \(u^{d-1+\ell}\) clears the pole at zero.
The roots are generically distinct since \(P\) is irreducible
over \(\mathbb C(z)\), by linearity in \(z\) and \(\gcd(u^d,A)=1\).
The roots and weights are algebraic in \(z\), so we can compare
pole orders on local branches in a common finite extension of
\(\mathbb C(z)\).

If \(\deg A>d\), the monic polynomial of the \(d\) small roots
would be a proper factor of \(P\) over \(\mathbb C(z)\).
To see its coefficients are rational, use the linear recurrence
with characteristic roots \(u_i\) for the sums \(C_\ell\).
Its coefficients are recovered from \(C_0,\ldots,C_{2d-1}\)
by solving a system with matrix \((C_{i+j})_{0\le i,j<d}\).
The matrix factors as a Vandermonde matrix times
\(\operatorname{diag}(w_i)\) times its transpose and is invertible.
This contradicts irreducibility.

If \(\deg A=d\), put \(c=[u^d]A\ne0\).
At \(z=1/c\) the product of the \(d\) roots has a pole,
so some root has a pole on a local algebraic branch.
Yet for each \(L\ge0\) the vector with entries \(u_i^L w_i\)
is obtained from \(C_L,\ldots,C_{L+d-1}\) by a fixed
inverse Vandermonde matrix. The entries of that matrix have
bounded pole orders at \(1/c\), independent of \(L\).
Polynomiality of all the \(C_\ell\) contradicts the growing
pole order of \(u_i^Lw_i\).

It remains to consider \(\deg A<d\).
Write \(b=u^eB(u)\) with \(e\ge1\) and \(B(0)\ne0\),
let \(D=\gcd(A,B)\), and put \(A_0=A/D\), \(B_0=B/D\),
\(k=d+e\). The polynomial \(R=u^kB_0-A_0\) has nonzero
constant term. The identity
\[
 u(A_0R'-A_0'R)=u^k\bigl((kB_0+uB_0')A_0-uB_0 A_0'\bigr)
\]
bounds the sum of its root multiplicities reduced by one
by \(\deg A_0+\deg B_0\). Indeed the bracket is nonzero by its
leading coefficient. Thus \(R\) has at least
\(k-\deg A_0>\deg D\) distinct roots.
One of them is a nonzero \(u_0\) with \(a(u_0)=b(u_0)=c\ne0\).

Now \(P\) is monic of degree \(d\). Taking the branch
\(u_i(1/c)=u_0\), Lagrange interpolation at its roots gives
\[
 u_i^{d-1}(1-zb(u_i))^{-a_0}
       =\sum_{\ell=0}^{d-1} C_\ell(z)\,
              [u^\ell]\frac{P(u,z)}{u-u_i}.
\]
All roots are finite at \(z=1/c\). The right side is regular
there on this branch if the \(C_\ell\) are polynomials.
The left side has a pole on the branch, since
\(1-zb(u_i)\) vanishes there and \(u_0\ne0\).
This final contradiction proves the criterion.
\end{proof}

The affine hypothesis matters. The safe phase \(G\) above has
lower endpoint \(u^{-(M+1)}(1+u)^M\) and upper endpoint
\(-u^M(1+u)^M(u+2)^{2M+1}\), so its endpoints have opposite
strict signs of the Laurent exponents.

Over a formally real field, block-invariant phases with at most two
Laurent powers of \(q\) also admit a support test. A nonzero phase of this kind
is pure exactly when its exponents are all strictly positive or
all strictly negative. Indeed, if one exponent is zero, the
constant term of the square is the square of its coefficient
in \(K[S]\). If the exponents are \(a<0<b\), the power
\(2(b-a)\) has constant term a positive integer times \((P^b Q^{-a})^2\), where \(P,Q\)
are the coefficient polynomials of \(q^a,q^b\). In both cases its trace is
nonzero. To see this over any ordered ground field, the rational
Gram matrix of \eqref{eq:beta} on any finite set of powers of \(S\)
is positive definite over \(\mathbb R\), so its rational
diagonalization has positive entries in every ordering.
For one-sided support the scalar torus gives a destabilizing
cocharacter. The same test therefore characterizes eventual
marked vanishing among the pure phases in this slice.

\section{Other norm traces}\label{sec:hermitian}

Suppose a connected reductive subgroup preserving \(q\), together
with scalars, acts transitively on \(X_q\) over \(\overline K\).
Its normalized trace equals \(\Lq\).
The orthogonal trace is invariant under all isometries by uniqueness,
and complete reducibility gives uniqueness for the smaller group.

\begin{corollary}\label{cor:hermitian}
Let \(h\) be a nondegenerate Hermitian form of positive rank \(n\)
over a quadratic \'{e}tale algebra or a quaternion algebra with its
canonical involution, over a characteristic-zero field \(K\).
On the open set \(h(v,v)\ne0\), take the normalized trace of the
isometry group and the scalar torus. In the quadratic \'{e}tale
case its kernel is Mathieu--Zhao exactly for \(n=1\).
In the quaternion case the kernel always fails to be Mathieu--Zhao.
In each failure case, a geometrically nonpower pure phase and a
linear polynomial detect every positive order over \(K\).
\end{corollary}

\begin{proof}
Write \(q(v)=h(v,v)\in K\). Over \(\overline K\), the quadratic
\'{e}tale algebra splits into two factors exchanged by the involution.
The space becomes a vector space and its dual, with norm
\(q(x,y)=y(x)\). The isometry group is \(\mathrm{GL}_n\), which
acts transitively on pairs with a given nonzero value of \(y(x)\):
choose a basis with first vector \(x\) and the other vectors in
\(\ker y\).

In the quaternion case the split involution is
\(B\mapsto J^{-1}B^{\mathsf T}J\) on two-by-two matrices, where
\(J=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\).
Write \(J_n\) for its block diagonal repetition and \(H\) for the
matrix of \(h\). The Hermitian identity says
\(\Omega=J_nH\) is a nondegenerate alternating matrix. A vector
becomes a matrix with columns \(x,y\); its norm is
\(x^{\mathsf T}\Omega y\), and the isometry group is
\(\mathrm{Sp}(\Omega)\). If this pairing is nonzero, the pair
extends to a symplectic basis after rescaling one vector.
This proves transitivity on each nonzero norm level.
In either case scalars move between such levels over \(\overline K\).

These split descriptions also show that \(q\) is nondegenerate
of dimension \(2n\) or \(4n\), respectively, and that the isometry
groups are connected reductive. The trace equality now gives the
assertions by Theorem~\ref{thm:main} and
Proposition~\ref{prop:linear}.
\end{proof}

\subsection*{The norm-one level of an isotropic form}

\begin{corollary}\label{cor:norm-one}
Let \(q\) be isotropic of dimension \(N\ge3\) over \(K\). The
normalized \(\SO(q)\)-trace on \(q=1\) has a geometrically nonpower
pure phase with a fixed polynomial multiplier detecting every order.
\end{corollary}

\begin{proof}
Write \(q=2xy+B\), set \(M=N-2\), \(S=B\) on the level \(q=1\),
and put \(T=1+x\). Use the phase
\[
             P=xT^M\bigl(2T^2 y-2-x\bigr)^{M+1}.
\]
The hyperbolic torus gives opposite weights to \(x,y\). The
rank-two derivations in Section~\ref{sec:beta} restrict to \(q=1\)
and give the same moments for \(S\). Thus on polynomials in
\(x,y\), the trace is constant term in \(x\) after substituting
\(y=(1-t^2)/(2x)\), followed by integration against
\(M t^{M-1}\,dt\). Indeed only equal exponents of \(x,y\)
survive, and \(xy=(1-S)/2\).

After the substitution, \(P=x^{-M}T^M(1-T^2t^2)^{M+1}\).
The endpoint calculation of Section~\ref{sec:endpoint}, now with
\(x\) as the Laurent variable, gives
\[
  \Lambda(P^m)=0,\qquad
  \Lambda(x^M P^m)
     =M\int_0^1 w^{M-1}(1-w^2)^{(M+1)m}\,dw\ne0 .
\]
For the nonpower assertion use \(x=0\), \(B=1\), \(y\ne1\)
over \(\overline K\). The condition \(B=1\) has nonzero differential
in the complementary block, so \(x\) is a local parameter in
a transverse direction and \(P\) has order one.
\end{proof}

For a positive-definite real form, the norm-one trace is spherical
averaging. The real sphere is Zariski dense in the level, so the
trace of the square of a nonzero real regular function is
strictly positive. The real kernel is therefore Mathieu--Zhao,
while Corollary~\ref{cor:norm-one} gives failure after extending
the same form to \(\mathbb C\) in dimension at least three.

\subsection*{Averaging by the special orthogonal group}

\begin{corollary}\label{cor:rotations-only}
Over \(\mathbb R\), the kernel of the \(\SO(q)\) Reynolds projection
on \(\mathbb R[V,q^{-1}]\) is Mathieu--Zhao exactly when \(q\) is
definite or \(N\le2\). Over any characteristic-zero field the kernel
is Mathieu--Zhao for \(N\le2\), and it fails for isotropic \(q\) of
dimension at least three.
\end{corollary}

\begin{proof}
For \(N=1\) the projection is the identity. For \(N\ge2\) it
projects onto \(K[q,q^{-1}]\) and is linear over that ring.
After localizing these invariants it becomes the normalized trace
on the generic level \(q=t\) over \(K(t)\). The group \(\SO(q)\) is
geometrically transitive on this level, and the map remains
invariant and normalized.
The Mathieu property is equivalent before and after this localization:
powers and marked powers of fractions differ from those of their
numerators by invertible invariant factors, and the invariant ring
embeds in \(K(t)\).

For \(N=2\) the generic level after splitting is a Laurent polynomial ring with constant
term trace, so the argument of Section~\ref{sec:positive} applies.
For isotropic \(q\) of dimension at least three, \(q/t\) is isotropic
over \(K(t)\). Corollary~\ref{cor:norm-one} gives a witness on \(q=t\).
Clearing invariant denominators gives a witness on \(X_q\).

Finally, for a definite real form and nonzero \(f\), choose a real
point of \(X_q\) where \(f\) is nonzero. Evaluating the projection of
\(f^2\) on the sphere through that point gives a positive spherical
average. Thus a pure phase must be zero. Every indefinite
nondegenerate real form is isotropic, which completes the classification.
\end{proof}

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.

\end{document}